\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=5.92in,textheight=8.88in,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{26,63,101}
\usepackage[colorlinks=true,allcolors=inkblue,bookmarksnumbered=true,
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdftitle={An improved logarithmic condition for almost everywhere convergence of planar spherical Fourier integrals},
  pdfsubject={Harmonic analysis, spherical Fourier integrals},
  pdfkeywords={Fourier inversion, almost everywhere convergence, variation norm}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\mesh}{\mathcal D}
\newcommand{\ls}{\mathcal L}
\DeclareMathOperator{\supp}{supp}
\allowdisplaybreaks[1]
\title[Planar spherical Fourier integrals]{An improved logarithmic condition for\\
almost everywhere convergence of\\
planar spherical Fourier integrals}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 10pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
    \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
    \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
  \endgroup}
\makeatother
\date{}

\begin{document}
\begin{abstract}
We consider sharp spherical partial Fourier integrals in the plane.
On the unit annulus we prove an $L^2$ maximal bound of order
$(1+J)^{1/2+\varepsilon}$ for $2^J$ equally spaced radial increments,
for every $\varepsilon>0$.
It follows that the partial integrals of $f\in L^2(\R^2)$ converge almost
everywhere through all real radii if, for some $\alpha>0$, the Fourier
energy of every smooth compactly supported localization of $f$ is
integrable with weight $(1+\log^+|\xi|)^{1+\alpha}$.
The same global condition on $f$ suffices.
This lowers the exponent $2$ furnished by the Rademacher--Menshov
inequality to any fixed exponent greater than $1$.
For a radial step $w$, we count the selected cutoffs on squares of side
$w^{-1/2}$.
A sectorial variation estimate controls the frequently selected cutoffs,
while a bilinear estimate on rotated rectangles controls the remaining
increments.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{sec:intro}

For $f\in L^2(\R^2)$ consider the spherical partial Fourier integrals
\[
 S_R f(x)=\int_{|\xi|\le R}\widehat f(\xi)e(x\cdot\xi)\dd\xi,
 \qquad R>0,
\]
where $e(t)=\exp(2\pi i t)$ and $\widehat f$ is the Plancherel
transform with kernel $e(-x\cdot\xi)$. We seek a logarithmic
regularity condition ensuring that $S_R f\to f$ almost everywhere.

In one dimension the Carleson--Hunt theorem
\cite{Carleson,Hunt} gives almost everywhere convergence of Fourier
series in $L^2$. The corresponding result for Fourier integrals
follows from the variation theorem of Oberlin, Seeger, Tao, Thiele
and Wright \cite{OSTTW}.
In higher dimensions Fefferman's ball multiplier theorem
\cite{Fefferman} rules out $L^p$ boundedness even at a fixed radius
for $1<p<\infty$, $p\ne2$.
At $p=2$ each cutoff is an orthogonal projection. In dimensions
$d\ge2$ the question is whether these projections converge almost
everywhere to $f$ for every $f\in L^2(\R^d)$ \cite[p.~43]{Twomey}.

Carbery and Soria \cite{CS} studied convergence for Sobolev data
and established an $L^2$ localization principle.
In his survey Carbery \cite[\S\,10, Theorem~10.1(ii) and the
following paragraph]{Carbery} records a sufficient condition with a
squared logarithm and asks whether the exponent can be lowered to $1$.
We obtain every exponent strictly greater than $1$ in the planar $L^2$ case.

Let $A=\{\xi\in\R^2:1<|\xi|\le2\}$ and, for $g\in L^2(A)$, set
\[
 P_u g(x)=\int_{1<|\xi|\le1+u}g(\xi)e(x\cdot\xi)\dd\xi,
 \qquad 0\le u\le1 .
\]
Extend $g$ by zero off $A$. Since $L^2\subset L^1$ on bounded sets
and circles have measure zero, dominated convergence gives joint
continuity in position and radius for $P_u g$ and $S_R f$. Hence
suprema over compact intervals of radii are measurable.

\begin{theorem}\label{thm:main}
For each $\varepsilon>0$ there is a constant $C_\varepsilon$ such
that for every integer $J\ge1$ and every $g\in L^2(A)$, the maximum
over integer indices satisfies
\begin{equation}\label{eq:main}
 \Big\|\max_{0\le k\le 2^J}
    |P_{k2^{-J}}g|\Big\|_{L^2(\R^2)}
 \le C_\varepsilon(1+J)^{1/2+\varepsilon}\|g\|_2 .
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:ae}
Let $f\in L^2(\R^2)$. Suppose that for some $\alpha>0$ and every
$\phi\in C_c^\infty(\R^2)$,
\begin{equation}\label{eq:log}
 \int_{\R^2}|\widehat{\phi f}(\xi)|^2
            (1+\log^+|\xi|)^{1+\alpha}\dd\xi<\infty .
\end{equation}
Then $S_R f(x)\to f(x)$ for almost every $x$ as $R$ tends to infinity
through all positive real values. The conclusion also holds if
\eqref{eq:log} is assumed directly with $f$ in place of $\phi f$.
Here $\log^+s=\max(0,\log s)$ for $s>0$ and $\log^+0=0$.
\end{corollary}

\begin{remark}\label{rem:range}
The $2^J$ successive increments in \eqref{eq:main} have disjoint
Fourier supports up to null sets. The Rademacher--Menshov inequality
\cite{Rademacher,Menshov} therefore gives a bound $C(1+J)\|g\|_2$.
Indeed, each prefix is a sum of at most one aligned dyadic block of
each length. At a fixed length, the $L^2$ norm of the square function
of all block sums is $\|g\|_2$ by orthogonality. Summing the $J+1$
bounds gives the factor $1+J$. Squaring it in the passage to
\eqref{eq:log} gives the exponent $2$. Theorem~\ref{thm:main} leaves
both the exponent $1$ and the case of unrestricted $L^2(\R^2)$ data
undecided.
\end{remark}

\subsection*{Outline of the proof}
At radial step $w=2^{-j}$, two geometric considerations lead to the
same spatial scale $L=w^{-1/2}$. Since $1-\cos t$ is comparable to
$t^2$ for small $t$, an aperture of order $L^{-1}=\sqrt w$ is the
largest for which replacing a circle by its tangent costs $O(w)$
in radius. On each such sector we use a one-dimensional variation
estimate. Projecting the dual test function onto slightly larger
sectors then allows a different short list of cutoffs on each square
of side $L$ (Section~\ref{sec:lists}).

For sectors separated by an angle of order $\tau\ge\sqrt w$, we
localize their product to rectangles of dimensions
$w^{-1}\times(\tau w^{-1})$. The shorter side is at least $L$,
with equality at $\tau=\sqrt w$. Thus a set of small density on the
squares has small density on every such rectangle, in every orientation
(Section~\ref{sec:sparse}). In Section~\ref{sec:stop} we stop at the
last depth at which the selected mesh value occupies a prescribed
fraction of its square. The stopped value belongs to a short list,
and the subsequent increments are supported on sparse sets.
Section~\ref{sec:real} passes from the finite meshes to all radii.
Constants denoted by $C$ may change from line to line. Subscripts
indicate dependence on parameters.

\section{Local lists of radii and sectorial variation}\label{sec:lists}

Fix $j\ge1$ and write $w=2^{-j}$, $L=w^{-1/2}$ and
$\mesh_j=\{0,w,\ldots,1\}$. Tile the plane by the half-open squares
$Q=L(k+[0,1)^2)$, $k\in\Z^2$.

\begin{proposition}\label{prop:lists}
For each $Q$ let $\ls_Q\subset\mesh_j$ have at most $K$ elements,
where $K\ge1$ is an integer. For every $\sigma>0$,
\begin{equation}\label{eq:lists}
 \left(\sum_Q\int_Q\max_{u\in\ls_Q}|P_u g(x)|^2\dd x\right)^{1/2}
 \le C_\sigma K^\sigma\|g\|_2 .
\end{equation}
The maximum over an empty list is zero. The constant is independent
of $j$ and of the lists, which may be chosen independently.
\end{proposition}

\subsection{Variation on a sector}
Partition the unit circle into $\lceil100 L\rceil$ half-open arcs
of equal length. Write $\theta$ for an arc and its sector, $\nu_\theta$
for its central unit vector, and $g_\theta=\ind_\theta g$.
For a path $F$ on a finite ordered set $\mesh$ put
\[
 V_0^r(F_u:u\in\mesh)=
 \sup_{\substack{u_0<\cdots<u_n\\u_i\in\mesh}}
 \left(|F_{u_0}|^r+\sum_{i=1}^n|F_{u_i}-F_{u_{i-1}}|^r\right)^{1/r}.
\]
We allow $n=0$. Thus each subsequence starts with a jump from zero.

\begin{lemma}\label{lem:var}
For $r>2$ and every sector $\theta$,
\begin{equation}\label{eq:var}
 \|V_0^r(P_u g_\theta:u\in\mesh_j)\|_2\le C_r\|g_\theta\|_2 .
\end{equation}
\end{lemma}

\begin{proof}
The support of $g_\theta$ already imposes $1<|\xi|\le2$. Replace
only the upper cutoff $|\xi|\le1+u$ by $\xi\cdot\nu_\theta\le1+u$.
On this sector, $1-\cos t\le t^2/2$ gives
\[
 0\le|\xi|-\xi\cdot\nu_\theta
 \le 2\left(1-\cos\frac{\pi}{100L}\right)
 \le\frac{\pi^2}{10^4}\,w<w .
\]
Thus the Fourier transform of the error $E_u$ vanishes outside
$1+u<|\xi|<1+u+w$ up to null sets. These bands are disjoint on
the mesh, so $\sum_{u\in\mesh_j}\|E_u\|_2^2\le\|g_\theta\|_2^2$
by Plancherel. Pointwise,
$V_0^r(E_u)\le2\|(E_u)\|_{\ell^r}\le2\|(E_u)\|_{\ell^2}$,
by the triangle inequality on each subsequence.

For the flat cutoffs let $H$ be a Schwartz function on $\R$ and put
\[
 \mathcal S_v H(t)=\int_{-\infty}^v \widehat H(s)e(ts)\dd s .
\]
Write $V^r$ for variation with only successive differences.
By \cite[Theorem~1.2, p.~422]{OSTTW},
$\|V^r(\mathcal S_v H:v\in\R)\|_{L^p_t}\le C_{p,r}\|H\|_p$
whenever $r>2$ and $r/(r-1)<p<\infty$. We take $p=2$, which lies
strictly in this range.

Use orthonormal coordinates $(\eta,s)$ with last axis $\nu_\theta$
and dual coordinates $(y,t)$. Invert first in $\eta$. By Plancherel
and Fubini, for almost every $y$ the resulting function $G_y(s)$ is
in $L^2([-2,2])$, extended by zero, with
$\int\|G_y\|_2^2\dd y=\|g_\theta\|_2^2$.
For such a $y$, write $F_v(t)=\int_{-\infty}^v G_y(s)e(ts)\dd s$.
Since $F_{-4}=0$, prepending $-4$ to each chosen subsequence gives
\[
 V_0^r(F_{1+u}:u\in\mesh_j)
 \le V^r\big(F_v:v\in\{-4\}\cup(1+\mesh_j)\big)
 \le V^r(F_v:v\in\R).
\]
Approximate $G_y$ in $L^2$ by smooth functions supported in $[-3,3]$.
Their inverse transforms are Schwartz. The corresponding truncated
integrals vanish at $v=-4$ and converge uniformly in $t,v$ by
Cauchy--Schwarz. Fatou's lemma, the cited theorem and integration
in $y$ give the bound for the flat cutoffs. Fubini identifies the iterated integrals
since $g_\theta\in L^1$. Adding the error estimate proves \eqref{eq:var}.
\end{proof}

\subsection{Weighted angular projections}
Choose real $\rho\in C_c^\infty((1/2,3))$ and
$\gamma\in C_c^\infty((-1,1))$ equal to one on $[1,2]$ and
$[-\pi/100,\pi/100]$, respectively. Let $M_\theta$ have symbol
\[
 m_\theta(\xi)=\rho(|\xi|)\gamma\big(L\arg_{\nu_\theta}\xi\big),
\]
where the signed angle is taken in $(-\pi,\pi]$. This symbol equals
one on $\theta\cap A$ and vanishes near the branch cut. Its supports
have bounded overlap as $\theta$ varies. Away from the origin, on the
radial support, the derivatives of the angle on this branch are
uniformly bounded, independently of the chosen axis. Hence
$|\partial^\beta m_\theta|\le C_\beta L^{|\beta|}$ with $C_\beta$
independent of $L$ and $\theta$.
For the center $x_Q$ of $Q$ put $\omega_Q(x)=(1+|x-x_Q|/L)^4$.

\begin{lemma}\label{lem:weighted}
For $h\in L^2(\R^2)$ supported on $Q$ one has
\begin{equation}\label{eq:weighted}
 \sum_\theta\int_{\R^2}\omega_Q|M_\theta h|^2\le C\|h\|_2^2,
 \qquad \sup_x\sum_Q\omega_Q(x)^{-1}\le C .
\end{equation}
\end{lemma}

\begin{proof}
The second estimate follows by summing fourth-power decay on the
planar lattice. For the first, translate $x_Q$ to zero and bound the
weight by $C(1+x_1^4/L^4+x_2^4/L^4)$. Plancherel and bounded overlap
give the unweighted estimate. For $i=1,2$ the product rule gives
\begin{align*}
 \sum_\theta\int \frac{x_i^4}{L^4}|M_\theta h|^2
 &=\frac{1}{(2\pi L)^4}\sum_\theta
             \|\partial_{\xi_i}^2(m_\theta\widehat h)\|_2^2\\
 &\le C\sum_{a=0}^2 L^{-2a}\|\partial_{\xi_i}^a\widehat h\|_2^2
 \le C'\sum_{a=0}^2 L^{-2a}\|x_i^a h\|_2^2
 \le C''\|h\|_2^2 .
\end{align*}
The derivatives belong to $L^2$ by the support assumption on $h$.
\end{proof}

\subsection{Summing the lists}
\begin{proof}[Proof of Proposition~\ref{prop:lists}]
Order each nonempty list increasingly. At each point of its square
choose the first index maximizing the modulus and keep the complex
value at that index. The selection is measurable and the output
belongs to $L^2$, being dominated by the full finite maximum.
Test it against a compactly supported $h\in L^2(\R^2)$.
We omit empty lists.

Repeat the last entry of each list to reach length $2^p$, where
$p=\lceil\log_2 K\rceil$, and set $u_{Q,0}=0$, so $P_{u_{Q,0}}=0$.
The binary expansion of the chosen index partitions its prefix into
aligned dyadic blocks, at most one of each length. Fix a length.
For each block $I=(a,b]\cap\Z$ of that length put
\[
 F_{\theta,Q,I}=P_{u_{Q,b}}g_\theta-P_{u_{Q,a}}g_\theta,\qquad
 h_{Q,I}=h\,\ind_{\{x\in Q:\ I\text{ is used at }x\}} .
\]
Each point uses at most one block of the given length. Consequently
$\sum_{Q,I}\|h_{Q,I}\|_2^2\le\|h\|_2^2$. Only finitely many squares
meet the support of $h$. Since $m_\theta$ is real and equals one on
the Fourier support of $F_{\theta,Q,I}$, the contribution at this
length is $S=\sum_{\theta,Q,I}\langle F_{\theta,Q,I},M_\theta h_{Q,I}\rangle$.
Weighted Cauchy--Schwarz gives
\begin{align*}
 |S|&\le
 \left(\sum_{\theta,Q,I}\int_{\R^2}\omega_Q^{-1}|F_{\theta,Q,I}|^2\right)^{1/2}
 \left(\sum_{\theta,Q,I}\int_{\R^2}\omega_Q|M_\theta h_{Q,I}|^2\right)^{1/2}\\
 &\le C\|h\|_2
 \left(\sum_{\theta,Q}\int_{\R^2}\omega_Q^{-1}\sum_I|F_{\theta,Q,I}|^2\right)^{1/2},
\end{align*}
where \eqref{eq:weighted} bounds the second factor after summing in
$\theta$ for each $Q,I$.

For fixed $\theta,Q$, the intervals $(u_{Q,a},u_{Q,b}]$ are ordered
and disjoint. The nonempty ones have distinct positive right
endpoints in $\ls_Q$, so there are at most $K$ of them. Listing
their endpoints in order, omitting repetitions and starting at
$u_{Q,0}=0$, captures every nonzero block increment. Since $P_0=0$,
the first block is included as well. H\"older's inequality gives
\[
 \sum_I|F_{\theta,Q,I}|^2
 \le K^{1-2/r}\left(\sum_I|F_{\theta,Q,I}|^r\right)^{2/r}
 \le K^{1-2/r} V_0^r(P_u g_\theta:u\in\mesh_j)^2 .
\]
The right side is independent of $Q$. Sum the inverse weights by
\eqref{eq:weighted}, apply \eqref{eq:var}, and use
$\sum_\theta\|g_\theta\|_2^2=\|g\|_2^2$.
Let $A_r$ denote the $L^2$ operator norm in the one-dimensional
variation theorem. We may take $C_r=A_r+2$ in \eqref{eq:var}.
Summing the $p+1$ lengths and using duality bounds the left side of
\eqref{eq:lists} by
\[
 C(2+A_r)(1+\lceil\log_2 K\rceil)K^{1/2-1/r}\|g\|_2 .
\]
Choose $r>2$ so that $1/2-1/r<\sigma$. The remaining power of $K$
absorbs the logarithmic factor. This proves \eqref{eq:lists}.
\end{proof}

\section{Energy of a thin annulus on a sparse set}\label{sec:sparse}

Retain $w=2^{-j}$, $L=w^{-1/2}$ and the squares $Q$ of
Section~\ref{sec:lists}.

\begin{proposition}\label{prop:sparse}
Suppose that $B\subset\R^2$ is measurable and $|B\cap Q|\le\delta L^2$
for every $Q$, where $0<\delta\le1$. Let $U\in L^2(\R^2)$ have Fourier
transform vanishing off a band $R<|\xi|\le R+w$ contained in $A$. Then
\begin{equation}\label{eq:sparse}
 \int_B|U|^2\le C(1+j)\sqrt\delta\,\|U\|_2^2 .
\end{equation}
\end{proposition}

\subsection{Localization on rotated rectangles}
Let $m=\lfloor j/2\rfloor$. For $0\le h\le m$ put
$\tau=2^{-h}$, so $\tau\ge\sqrt w$.
Given a unit vector $v$, let $R_y$ be the rectangle centered at $y$
with sides $1/w$ along $v$ and $\tau/w$ along $v^\perp$.
Both sides are at least $L$. The squares meeting $R_y$ lie in the
rectangle obtained by moving each edge out by $\sqrt2 L$.
The area increases by at most an absolute factor, whence
\begin{equation}\label{eq:rect}
 |B\cap R_y|\le C\delta\,\tau/w^2 .
\end{equation}

Fix $\eta=10^{-5}$. Choose a real Schwartz function $\Phi$ with
$|\Phi|\ge1$ on $[-1,1]^2$ and $\supp\widehat\Phi\subset[-\eta,\eta]^2$.
For instance, take twice the inverse transform of a nonnegative even
smooth bump of integral one supported in this frequency square.
The lower bound follows from $\cos(4\pi\eta)>1/2$. Put
\[
 \psi_y(x)=\Phi\big(w(x-y)\cdot v,(w/\tau)(x-y)\cdot v^\perp\big).
\]
Then $|\psi_y|\ge1$ on $R_y$ and
\begin{equation}\label{eq:average}
 \int_{\R^2}|\psi_y(x)|^2\dd y=\frac{\tau}{w^2}\|\Phi\|_2^2,
 \qquad
 \int_{\R^2}\ind_{R_y}(x)\dd y=\frac{\tau}{w^2}.
\end{equation}

Multiplication by $\psi_y$ shifts frequencies by vectors $z$ with
$|z\cdot v|\le\eta w$ and $|z\cdot v^\perp|\le\eta w/\tau$.
If the direction of $\xi\in A$ is within $4\pi\tau$ of $v$ modulo
$\pi$, then
\[
 |z|\le 2\eta w/\tau\le 2\eta\tau,\qquad
 \frac{|\xi\cdot z|}{|\xi|}\le(1+4\pi)\eta w,\qquad
 |z|^2\le4\eta^2w .
\]
As $|\xi|>1$ and $|z|\le 2\eta$, the denominator below is at
least $3/2$. Thus
\[
 \bigl|\,|\xi+z|-|\xi|\,\bigr|
 =\frac{\bigl|2\xi\cdot z+|z|^2\bigr|}{|\xi+z|+|\xi|}\le Cw .
\]
Integrating the angular speed along
$\xi+t z$, $0\le t\le1$, bounds the change in angle by
$|z|/(1-|z|)\le8\eta\tau$. The shifted radii lie in $[1/2,3]$.

\subsection{Products of separated sectors}
At depth $h$ partition $\R/\pi\Z$ into $2^h$ equal half-open
intervals starting at zero. Write $U_D$ for the part of $U$ whose
frequencies point into $D$ modulo $\pi$, so each $D$ represents two
opposite sectors. Take intervals $D,D'$ at cyclic index distance
two or three. There are no such pairs for $h<2$. Only distance two
occurs at $h=2$, and both distances occur for $h\ge3$.

Choose $v$ in the central direction of $D$. Both intervals are within
$4\pi\tau$ of $v$ modulo $\pi$ and their mutual angular distance is
at least $\pi\tau$. After the shifts above, the absolute sine of the
angle between any two frequencies in the respective supports of
$\widehat{\psi_y U_D}$ and $\widehat{\psi_y U_{D'}}$ is at least
$c\tau$. Indeed, $|\sin t|$ is $\pi$-periodic, so either sector
of each antipodal pair gives the same bound. The shortest angular
distance modulo $\pi$ after the shifts lies between
$(\pi-16\eta)\tau$ and $\pi/2$. Use $\sin t\ge2t/\pi$ on this interval.

We claim that
\begin{equation}\label{eq:bilinear}
 \big\||\psi_y|^2 U_D\overline{U_{D'}}\big\|_2
 \le C w\tau^{-1/2}\|\psi_y U_D\|_2\|\psi_y U_{D'}\|_2 .
\end{equation}
Set $a=\widehat{\psi_y U_D}$, $b=\widehat{\psi_y U_{D'}}$ and
$\Omega_u=\{\xi:\xi\in\supp a,\ \xi-u\in\supp b\}$.
If $\Omega_u$ is nonempty, transversality forces $u\ne0$.
On $\R^2\setminus\{0,u\}$ put $\Psi_u(\xi)=(|\xi|,|\xi-u|)$.
The two gradient rows give
\[
 |\det D\Psi_u(\xi)|
 =\left|\det\left(\frac{\xi}{|\xi|},\frac{\xi-u}{|\xi-u|}\right)\right|
 =|\sin\angle(\xi,\xi-u)|\ge c\tau
 \qquad(\xi\in\Omega_u).
\]
Thus $\Omega_u$ misses the line through $0$ and $u$. The map is
injective on each of the two open half-planes bounded by this line.
Indeed, subtracting the squared distances determines $\xi\cdot u$.
The first distance then gives the absolute value of the perpendicular
coordinate, whose sign is fixed on each half-plane. Both distances
range over intervals of length $O(w)$. Change of variables on the
two half-planes therefore gives $|\Omega_u|\le Cw^2/\tau$.
Consequently
\[
 \left|\int a(\xi)\overline{b(\xi-u)}\dd\xi\right|^2
 \le \frac{Cw^2}{\tau}\int |a(\xi)|^2|b(\xi-u)|^2\dd\xi .
\]
Integrating in $u$ gives \eqref{eq:bilinear} by Tonelli and
Plancherel. The product formula applies since $a,b$ are in $L^2$
with compact support and hence also in $L^1$.

By Cauchy--Schwarz on $B\cap R_y$, \eqref{eq:rect} and
\eqref{eq:bilinear},
\begin{align*}
 \int_{B\cap R_y}|U_D U_{D'}|
 &\le |B\cap R_y|^{1/2}
      \big\||\psi_y|^2 U_D\overline{U_{D'}}\big\|_2\\
 &\le C\sqrt\delta\,\|\psi_y U_D\|_2\|\psi_y U_{D'}\|_2 .
\end{align*}
Here $(\tau/w^2)^{1/2}(w\tau^{-1/2})=1$.
Integrate in $y$, use Cauchy--Schwarz on the right and apply
\eqref{eq:average} to both sides. Canceling $\tau/w^2$ yields
\begin{equation}\label{eq:separated}
 \int_B |U_D U_{D'}|\le C\sqrt\delta\,\|U_D\|_2\|U_{D'}\|_2 .
\end{equation}

\subsection{Neighboring sectors and the angular decomposition}
\begin{proof}[Proof of Proposition~\ref{prop:sparse}]
At $h=m$ we have $\sqrt w\le\tau\le\sqrt{2w}$.
Take $v$ in the central direction of $D$. By the shift bounds and
polar coordinates, the Fourier support of $\psi_y U_D$ has area at
most $Cw\tau$. Fourier inversion and Cauchy--Schwarz give
$\|\psi_y U_D\|_\infty^2\le Cw\tau\|\psi_y U_D\|_2^2$. Hence
\[
 \int_{B\cap R_y}|U_D|^2
 \le C\delta\,\frac{\tau}{w^2}\,w\tau\,\|\psi_y U_D\|_2^2
 \le C'\delta\|\psi_y U_D\|_2^2 .
\]
Here $(\tau/w^2)\,w\tau=\tau^2/w\le2$ at depth $m$.
Averaging in $y$ as above gives
$\int_B|U_D|^2\le C\delta\|U_D\|_2^2$.

To expand $|U|^2$, start with the single interval at depth zero.
At each refinement expand only the products for which the parent
intervals coincide or are neighbors. Keep a product as soon as
its indices cease to coincide or be neighbors. At this first
separation their cyclic distance is two or three. Thus at each
depth every interval has at most four partners. By
\eqref{eq:separated}, $2ab\le a^2+b^2$ and
$\sum_D\|U_D\|_2^2=\|U\|_2^2$, all the products kept at that depth
contribute at most $C\sqrt\delta\|U\|_2^2$ in absolute integral.

The remaining products at depth $m$ have at most three partners
per interval, including the interval itself. By the single-sector
bound and Cauchy--Schwarz their total contribution is at most
$C\delta\|U\|_2^2$. Every ordered pair has been counted exactly once.
Summing over the depths proves \eqref{eq:sparse}, also when $m=0$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:stop}

The last endpoint $k=2^J$ costs $\|g\|_2$ by Plancherel. Among the
remaining indices choose the least $\lambda(x)\in\{0,\ldots,2^J-1\}$
attaining the maximum modulus. For $0\le j\le J$ put
\[
 u_j(x)=2^{-j}\lfloor 2^{j-J}\lambda(x)\rfloor,\qquad
 \Delta_j g(x)=P_{u_j(x)}g(x)-P_{u_{j-1}(x)}g(x)\quad (j\ge1).
\]
Then $u_0=0$ and $u_J=2^{-J}\lambda$. Let $Q_j(x)$ be the square
containing $x$ in the tiling of side $L_j=2^{j/2}$. For $0<\delta\le1$
define
\begin{align*}
 p_j(x)&=L_j^{-2}\big|\{z\in Q_j(x):u_j(z)=u_j(x)\}\big|,\\
 b(x)&=\max\big(\{0\}\cup\{1\le j\le J:p_j(x)\ge\delta\}\big).
\end{align*}
These functions are measurable. The density refers to the actual
value of $u_j$ on its own grid. The spatial grids need not be nested.
Pointwise telescoping gives
\[
 P_{u_J(x)}g(x)=P_{u_{b(x)}(x)}g(x)
       +\sum_{j=1}^J\ind_{\{b(x)<j\}}\Delta_jg(x).
\]

For $1\le j\le J$ and a square $Q$ in the $j$th tiling, define
\[
 \ls_{Q,j}=\big\{u\in\mesh_j:
           |\{z\in Q:u_j(z)=u\}|\ge\delta L_j^2\big\}.
\]
The level sets are disjoint, so $\#\ls_{Q,j}\le K=\lfloor\delta^{-1}\rfloor$,
an integer at least one. On $\{b=j\}$ we have
$u_j(x)\in\ls_{Q_j(x),j}$. Apply
Proposition~\ref{prop:lists} at each $j$ and add in squares over
the disjoint sets $\{b=j\}$. The term with $b=0$ vanishes. Thus
\begin{equation}\label{eq:dense}
 \left\|x\mapsto P_{u_{b(x)}(x)}g(x)\right\|_2
 \le C_\sigma\sqrt J\,\delta^{-\sigma}\|g\|_2 .
\end{equation}

Fix $j\ge1$ and put $w=2^{-j}$. For $0\le i<2^{j-1}$, both
$u_j(x)=2iw$ and $u_j(x)=(2i+1)w$ give $u_{j-1}(x)=2iw$.
In the even case $\Delta_jg(x)=0$. In the odd case the increment
uses the band $1+2iw<|\xi|\le1+(2i+1)w$. Put
\[
 B_i=\{x:b(x)<j,\ u_j(x)=(2i+1)w\},\qquad 0\le i<2^{j-1}.
\]
If $B_i$ meets a square $Q$ of side $L_j$, take any $x\in B_i\cap Q$.
The fraction of $Q$ occupied by the entire level set
$\{u_j=(2i+1)w\}$ is $p_j(x)<\delta$. In particular $B_i$ has density
less than $\delta$ there. Apply Proposition~\ref{prop:sparse} to
each band on $B_i$. Both the output sets and the input bands are
pairwise disjoint as $i$ varies, giving
\begin{equation}\label{eq:tail}
 \|\ind_{\{b<j\}}\Delta_jg\|_2
     \le C(1+j)^{1/2}\delta^{1/4}\|g\|_2 .
\end{equation}
Summing \eqref{eq:tail} by the triangle inequality costs at most
$C(1+J)^{3/2}\delta^{1/4}\|g\|_2$. Take
$\delta=(1+J)^{-6}$ and $\sigma=\varepsilon/6$. The tail is now
bounded by $C\|g\|_2$, while \eqref{eq:dense} costs at most
$C_\varepsilon(1+J)^{1/2+\varepsilon}\|g\|_2$. Adding the
$\|g\|_2$ contribution of $k=2^J$ proves \eqref{eq:main}.\hfill$\square$

\section{Passage to all real radii}\label{sec:real}

We first record two facts that require only $f\in L^2(\R^2)$.

\begin{lemma}\label{lem:dyadic}
One has $S_{2^j}f(x)\to f(x)$ almost everywhere as $j\to\infty$.
\end{lemma}

\begin{proof}
Take $\zeta\in C_c^\infty(\R^2)$ with $0\le\zeta\le1$, equal to one
on the closed unit disk and supported in $|\xi|<2$. Put
$K=\check{\zeta}$, the inverse Fourier transform of $\zeta$, and
$K_j(x)=2^{2j}K(2^jx)$. Then $\int K=1$.
At a finite Lebesgue point $x$ of $f$ put
\[
 a_x(t)=\frac{1}{\pi t^2}\int_{|y|<t}|f(x-y)-f(x)|\dd y .
\]
This tends to zero as $t\downarrow0$. For $t$ bounded away from
zero, $a_x(t)\le |f(x)|+\|f\|_2/(\sqrt\pi\,t)$ by Cauchy--Schwarz.
Hence $a_x$ is bounded on $(0,\infty)$. Splitting the integral
into $|y|<2^{-j}$ and successive doubled annuli and using
$|K_j(y)|\le C2^{2j}(1+2^j|y|)^{-3}$ gives
\[
 |K_j*f(x)-f(x)|\le C'\sum_{\ell\ge0}2^{-\ell}a_x(2^{\ell-j})
       \longrightarrow0 .
\]
The limit follows by dominated convergence with majorant
$2^{-\ell}\sup_{t>0}a_x(t)$. The Lebesgue differentiation theorem
gives a full measure set of such points.
The multipliers of $S_{2^j}$ and convolution by $K_j$ can differ only
on $2^j<|\xi|<2^{j+1}$, and their difference has modulus at most one.
By Plancherel,
$\sum_{j\ge0}\|S_{2^j}f-K_j*f\|_2^2\le\|\widehat f\|_2^2$.
Tonelli's theorem finishes the proof.
\end{proof}

\begin{lemma}\label{lem:unit}
For every $T>0$,
\begin{equation}\label{eq:unit}
 \sum_{n\ge1}\int_{|x|\le T}
   \sup_{n\le R\le n+1}|S_R f(x)-S_n f(x)|^2\dd x
 \le 8\sqrt2\,T\|f\|_2^2 .
\end{equation}
\end{lemma}

\begin{proof}
Partition the nonzero frequencies into four pieces according to the
coordinate of greatest absolute value and its sign, breaking ties by
the smaller index. On each piece choose that signed axis as the
positive last axis. Write $(\eta,s)$ and $(y,t)$ for frequency and
spatial coordinates in this frame. Here $s\ge|\xi|/\sqrt2$.
Let $G$ be $\widehat f$ restricted to the piece and zero elsewhere.
For $|\eta|<r$ put $s_r=(r^2-\eta^2)^{1/2}$ and define
\[
 H_r(y,t)=\int_{|\eta|<r}
          G(\eta,s_r)e(y\eta+t s_r)\frac{r}{s_r}\dd\eta .
\]
Where $G(\eta,s_r)\ne0$ we have $|\eta|\le s_r$, so
$s_r\ge r/\sqrt2$ and $r/s_r\le\sqrt2$. In particular the integrand
vanishes near $|\eta|=r$. Since $\dd s=(r/s_r)\dd r$,
the contribution of the piece to
$S_R f-S_n f$ is $\int_n^R H_r\dd r$. Fubini and this substitution
apply by absolute integrability on each bounded band.
For fixed $t$, Plancherel in $\eta$ gives
\[
 \int_1^\infty\int_\R |H_r(y,t)|^2\dd y\dd r
 =\int_{\substack{|(\eta,s)|\ge1\\s>0}}
     |G(\eta,s)|^2\frac{|(\eta,s)|}{s}\dd\eta\dd s
 \le\sqrt2\|G\|_2^2 .
\]
Indeed the squared norm of the transverse integrand integrates to
the middle expression by the same substitution, so it is finite
for almost every $r$. On each unit interval Cauchy--Schwarz bounds
the squared supremum of the increment by $\int_n^{n+1}|H_r|^2\dd r$.
Integrate over $|t|\le T$ and all $y$, and sum over $n$. The inequality
$|\sum_{i=1}^4 z_i|^2\le4\sum_{i=1}^4|z_i|^2$ and disjointness of
the four frequency pieces give \eqref{eq:unit}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ae}]
First assume the global condition. For $N=2^J$, $J\ge1$, apply
Theorem~\ref{thm:main} to $g(\eta)=N^2\widehat f(N\eta)$ on $A$
at the spatial point $Nx$. The spatial Jacobian $N^{-2}$ cancels
the factor $N^2$ in the squared input norm. For integer $n$ we obtain
\[
 \Big\|\max_{N\le n\le2N}|S_n f-S_N f|\Big\|_2^2
 \le C_\varepsilon^2(1+J)^{1+2\varepsilon}
       \int_{N<|\xi|\le2N}|\widehat f(\xi)|^2\dd\xi .
\]
On $N<|\xi|\le2N$, we have $J\log 2<\log|\xi|$. Thus with
$\varepsilon=\alpha/2$,
\[
 (1+J)^{1+2\varepsilon}
 \le (\log 2)^{-1-\alpha}(1+\log^+|\xi|)^{1+\alpha}.
\]
The disjoint annuli and the global hypothesis make the squared
maximal norms summable over $J$. The maxima tend to zero almost
everywhere by Tonelli's theorem.
Lemma~\ref{lem:dyadic} gives convergence at the left endpoints.
By Lemma~\ref{lem:unit} the maximal deviations on unit intervals
also tend to zero almost everywhere, first on each ball and then on
the plane by taking integer $T$. Together these limits give convergence
on a single set of full measure through all real radii.

Now assume \eqref{eq:log}. Fix a positive integer $T$ and choose
$\chi,\phi\in C_c^\infty(\R^2)$ with $\chi=1$ on $|x|\le T$ and
$\phi=1$ on $\supp\chi$. The global result applies to $\phi f$.
For $F=(1-\phi)f$ we have $\chi F=0$. Subtracting $S_n(\chi F)$
from $\chi S_n F$ and taking Fourier transforms gives
\[
 \widehat{\chi S_n F}(\xi)=
 \int_{\R^2}\widehat\chi(\eta)
  \big(\ind_{\{|\xi-\eta|\le n\}}-\ind_{\{|\xi|\le n\}}\big)
  \widehat F(\xi-\eta)\dd\eta .
\]
The convolution formula holds by $L^2$ approximation since
$\widehat\chi\in L^1$. For fixed $\xi,\eta$, the indicators differ
for at most $1+|\eta|$ integers $n$, by the reverse triangle inequality.
Apply Minkowski's inequality in $L^2_\xi(\ell^2_n)$ first for finitely
many $n$, then pass to the limit and use Plancherel to obtain
\[
 \left(\sum_{n\ge1}\|\chi S_n F\|_2^2\right)^{1/2}
 \le \|F\|_2\int_{\R^2}|\widehat\chi(\eta)|(1+|\eta|)^{1/2}\dd\eta
 <\infty .
\]
Thus $S_n F\to0$ almost everywhere on $|x|\le T$.
Lemma~\ref{lem:unit} gives the same conclusion for all real radii.
Adding back $\phi f$ and exhausting the plane by the integer balls
proves the corollary.
\end{proof}

\section{Concluding remarks}

\subsection*{The logarithmic loss}
The factor $\sqrt{J}$ in~\eqref{eq:dense} comes from summing over
stopping depths. Although the sets $\{b=j\}$ are disjoint in space,
each depth uses the full energy $\|g\|_2^2$. A bound in
\eqref{eq:lists} independent of $K$ would suffice for exponent $1$
in \eqref{eq:log}. The argument gives no weak $(2,2)$ bound uniform
in $J$ and leaves convergence for arbitrary planar $L^2$ data open.

The proof only uses finiteness of the one-dimensional variation norm
$A_r$ for fixed $r>2$. To see how its size enters, suppose that
$A_r\le C(r-2)^{-\beta}$ for $2<r\le3$ and some $\beta\ge0$.
Take $q=1+\log K$ and $r=2+1/q$. Then
$(1/2-1/r)\log K\le q/(4q+2)<1/4$. The proof of Proposition~\ref{prop:lists}
would then give the bound $C' q^{1+\beta}\|g\|_2$ in \eqref{eq:lists}. With $K=(1+J)^6$ in Section~\ref{sec:stop}, the
right side of \eqref{eq:main} could then be replaced by
\[
 C''(1+J)^{1/2}\big(\log(2+J)\big)^{1+\beta}\|g\|_2 .
\]
This implication is conditional on the stated growth bound.

\subsection*{The role of dimension}
The local list argument works in any fixed dimension $d\ge3$.
Use the Voronoi cells of a maximal $1/(100L)$-separated set on
the sphere, breaking ties by index. The cells have diameter
$O(L^{-1})$, and the enlarged caps of radius $1/L$ have bounded
overlap by packing. Apply the same one-dimensional
estimate after inversion in $d-1$ transverse variables. In
\eqref{eq:weighted} use a weight of even degree $2m>d$ and take $m$
derivatives in each coordinate separately. The lattice sum converges
and the product rule gives the same bound, with constants depending on $d$.

For the analogue of \eqref{eq:separated}, take two caps of aperture
$c\tau$ whose axes make an angle $\tau\in[\sqrt w,1]$.
Localize to a box of length $w^{-1}$ along the first axis and width
$\tau/w$ in each of the other $d-1$ directions. Since every side
is at least $L$, the density on the box is $O_d(\delta)$ as in
\eqref{eq:rect}. Taking the Fourier support of the bump sufficiently
small relative to $c$ keeps the radial widths $O(w)$ and the angular
widths $O(c\tau)$ by the shift estimates of Section~\ref{sec:sparse}.
Let $V$ be the plane spanned by the axes and $\pi_V$ the orthogonal
projection onto $V$. Fix $u\in\R^d$ and suppose that $\xi$ and
$\xi-u$ lie in the respective localized Fourier supports.
Write $\xi=v+z$ with $v\in V$ and $z\in V^\perp$. On the slice
with $z$ fixed, the gradients in $v$ of $|\xi|$ and $|\xi-u|$ are
\[
 \pi_V\!\left(\frac{\xi}{|\xi|}\right)
 \quad\text{and}\quad
 \pi_V\!\left(\frac{\xi-u}{|\xi-u|}\right),
\]
respectively. The absolute value of their determinant differs from
$\sin\tau$ by $O(c\tau)$ and hence is bounded below by a multiple
of $\tau$ for small $c$. The projected centers $0$ and $\pi_V u$
are distinct, since otherwise the gradients would be parallel.
Subtracting $|z|^2$ and $|z-(u-\pi_V u)|^2$ from the respective
squared distances gives $|v|^2$ and $|v-\pi_V u|^2$. These determine
at most two points in the slice, as in Section~\ref{sec:sparse}.
The variable $z$ ranges over a ball of radius $O(\tau)$. Thus the
overlap bound is $O_d((w^2/\tau)\tau^{d-2})$. The product of the
square roots of the box volume and this bound contains the factor
\[
 \left(\frac{\tau^{d-1}}{w^d}\right)^{1/2}
 \left(w^2\tau^{d-3}\right)^{1/2}
 =\left(\frac{\tau}{\sqrt w}\right)^{d-2}.
\]
This factor is one in the plane. For $d\ge3$ it grows with
$\tau/\sqrt w$, so this calculation fails to give a uniform
estimate for separated caps.

\section*{Use of generative AI}
We used generative AI tools to help develop the mathematical arguments. We also used OpenAI Codex to draft and revise the manuscript and write verification scripts. Section~\ref{sec:stop} describes the checks performed and their scope. The authors take responsibility for the contents of this paper.

\par\noindent\textit{Lean 4 source.} \href{https://github.com/alizeisnotalice/PTZ-Lean/tree/6415303a007f29f9d9bf29b6fb2a92765f855d12/Papers/an-improved-logarithmic-condition-for-almost-everywhere-convergence-of-planar-spherical-fourier-integrals}{Paper-specific Lean 4 repository (fixed commit).}\par

\end{document}